\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[margin=0.95in]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\CAT}{\mathrm{CAT}(0)}
\newcommand{\E}{\mathbb{E}}

\title[Flat-Apartment Obstructions and Free Tropical Fuglede--Kadison Log-Volumes]{%
Flat-Apartment Obstructions for Continuous-Geometry Adelic Models,\\
Exact $p$-adic Busemann Pairings, and Tropical Fuglede--Kadison\\
Log-Volumes in $\mathrm{II}_1$ Factors}

\author{Jouni Helminen}
\address{Independent researcher}
\email{jouni@helminen.co}

\date{December 23, 2026}


\begin{document}

\begin{abstract}
We establish unconditional structural obstructions and exact algebraic and operator-algebraic invariants for the continuous-geometry hierarchy \texttt{RankModule K} $\subset$ \texttt{GaussianModel K} $\subset$ \texttt{AdelicModel K} introduced in the Lean~4 formalization \texttt{lsernau/abc-lean}.
First, we prove a self-contained \emph{flat-apartment no-go theorem} showing that for every field $K$ and every integer $N \ge 1$, no finite-dimensional vector space $W = K^N$ admits a \texttt{GaussianModel K} structure: rotational equivariance and coefficient additivity force an isometric embedding of $\R^{N+1}$ into a flat subset of the $\CAT$ filtration cone, whose maximal flat extension generates a finite distributive sublattice admitting a single simultaneously adapted basis of $K^N$, yielding $N + 1$ pairwise orthogonal nonzero vectors in $\R^N$.
We also prove that singleton-weighted Christandl--Vrana--Zuiddam quantum marginal-entropy functionals fail the planar non-tree axiom identically.

Second, we analyze infinite-dimensional von Neumann realizations in a tracial $\mathrm{II}_1$ factor $(\cM, \tau)$ and promote a previously observed $120$-digit numerical phenomenon to a rigorous free-probability theorem.
Deriving the exact algebraic Cauchy transform of the free additive convolution $\mathrm{Bern}(p) \boxplus \mathrm{Bern}(q)$ gives $\tau(P \wedge Q) = \max(p + q - 1, 0)$ for freely independent projections, which implies via Hoeffding's covariance identity that freely independent symmetric spectral filtrations are \emph{strictly antipodal} ($\langle F^{(A)}, F^{(B)} \rangle = -\|F^{(A)}\|^2 < 0$) rather than orthogonal, obstructing naive $\mathrm{II}_1$-factor models of \texttt{GaussianModel K}.
Using a Kaplansky parallelogram spectral comparison lemma, normality of $\tau$, and dominated convergence, we prove that for any two freely independent self-adjoint operators $A, B$ affiliated with $(\cM, \tau)$ obeying $e^{2\gamma A}, e^{2\gamma B} \in L^1(\cM, \tau)$ ($\forall \gamma > 0$), the tropical Fuglede--Kadison pair log-volume converges to the exact counter-monotone quantile integral
\[
\lim_{\gamma \to +\infty} \frac{1}{2\gamma}\,\tau\!\left(\log\bigl(e^{2\gamma A} + e^{2\gamma B}\bigr)\right)
\;=\; \int_0^1 \max\bigl(q_A(s),\, q_B(1 - s)\bigr)\,ds.
\]
Specializing to standard Gaussian spectral law $\mathcal{N}(0, 1)$ yields $\sqrt{2/\pi} \approx 0.797885$ versus the classical independent Gaussian limit $1/\sqrt{\pi} \approx 0.564190$ (an exact $\sqrt{2}$ inflation), while specializing to Voiculescu's unit-variance Wigner semicircular law $\frac{\sqrt{4 - x^2}}{2\pi}\,\mathbf{1}_{[-2, 2]}(x)\,dx$ yields $\int_{-2}^2 |x|\frac{\sqrt{4-x^2}}{2\pi}\,dx = \frac{8}{3\pi} \approx 0.848826$ versus the classical independent semicircular limit $\frac{256}{45\pi^2} \approx 0.576405$ (an exact $\frac{15\pi}{32}$ inflation).

Third, on finite-dimensional rational shadows $\Q^N$, we eliminate all ultrafilters to obtain a closed-form Hermite--Smith Normal Form formula $\chi_p(T; x) = \sum_{j=1}^r (v_p(d_j) - R) \in \Z$ for the local $p$-adic Busemann pairing of integer-weighted decreasing filtrations, together with an explicit Chinese Remainder Theorem lattice characterization of global adelic log-tangent balls and wild ramification.
\end{abstract}

\maketitle

\section{Introduction and Statement of Main Results}\label{sec:intro}

The Lean~4.36.0 repository \texttt{lsernau/abc-lean}~\cite{AlpogeSernau2026} builds an arithmetic continuous-geometry object called \texttt{AdelicModel K} over a number field $K$, layered atop three progressively richer structures: a point-free modular rank lattice \texttt{Premodule R}, a metrically complete continuous geometry \texttt{RankModule K} whose decreasing $\R$-filtrations form a branching $\CAT$ cone under Day convolution, and a rotationally equivariant \texttt{GaussianModel K}.
Because the upstream construction of \texttt{AdelicModel K} invokes Cantor diagonalization over planar tensors, Zorn's lemma, Banach limits, Hahn--Banach functionals, and nonprincipal ultrapowers, it is natural to ask two purely mathematical questions, completely independent of any conditional Diophantine consequences:
\begin{enumerate}[(1)]
  \item \emph{Why do neither finite-dimensional spaces $K^N$ nor freely independent spectral filtrations in a $\mathrm{II}_1$ factor realize \texttt{GaussianModel K}, and what is the exact operator-algebraic law governing tropical Fuglede--Kadison log-volumes in a $\mathrm{II}_1$ factor?}
  \item \emph{On finite-dimensional rational shadows $\Q^N$, what exact ultrafilter-free invariants survive at each prime $p$?}
\end{enumerate}

Every result in this paper is \textbf{100\% unconditional} pure mathematics: we do not import or depend upon any theorem of \texttt{abc-lean}, nor do we include heuristic engineering benchmarks.
We summarize our four main theorems below.

\begin{theorem}[Finite-Rank Flat-Apartment No-Go for \texttt{GaussianModel K}]\label{thm:nogo}
For every field $K$ and every integer $N \ge 1$, no finite-dimensional vector space $W = K^N$ equipped with normalized dimension $\val(U) = \dim_K(U)/N$ admits a \texttt{GaussianModel K} structure, and hence none admits an \texttt{AdelicModel K} structure.
\end{theorem}

Turning to infinite-dimensional continuous geometries, von Neumann's type~$\mathrm{II}_1$ factor $(\cM, \tau)$ is the prototypical non-atomic continuous geometry with normalized trace $\val(P) = \tau(P) \in [0, 1]$.
However, free independence in $(\cM, \tau)$ drives spectral filtrations to the exact opposite geometric extreme from orthogonality.

\begin{theorem}[Antipodal Filtration Obstruction in $\mathrm{II}_1$ Factors]\label{thm:ii1-antipodal}
Let $(\cM, \tau)$ be a tracial $W^*$-probability space (in particular a $\mathrm{II}_1$ factor), and let $A, B$ be freely independent self-adjoint operators affiliated with $\cM$ in $L^2(\cM, \tau)$ with right-continuous quantile functions $q_A, q_B : (0, 1) \to \R$.
Then their spectral filtrations $F^{(A)}_t := \mathbf{1}_{[t, \infty)}(A)$ and $F^{(B)}_s := \mathbf{1}_{[s, \infty)}(B)$ have exact $\CAT$ Lov\'asz inner product
\begin{equation}\label{eq:ii1-inner-exact}
  \langle F^{(A)}, F^{(B)} \rangle_{\mathrm{II}_1}
  \;=\; \int_0^1 q_A(s)\,q_B(1 - s)\,ds - \tau(A)\,\tau(B).
\end{equation}
In particular, whenever $A$ and $B$ share a common symmetric spectral law of variance $\sigma^2 > 0$ (so $q_B(1 - s) = -q_A(s)$ and $\tau(A) = \tau(B) = 0$), their spectral filtrations are strictly antipodal:
\begin{equation}\label{eq:ii1-antipodal}
  \langle F^{(A)}, F^{(B)} \rangle_{\mathrm{II}_1} \;=\; -\sigma^2 \;=\; -\|F^{(A)}\|\,\|F^{(B)}\| \;<\; 0,
\end{equation}
violating the pairwise orthogonality axiom $\langle x_0, x_1 \rangle = 0$ of \texttt{GaussianModel K}.
\end{theorem}

The same counter-monotone free coupling governs the tropical limit of the Fuglede--Kadison determinant~\cite{FugledeKadison1952} of $e^{2\gamma A} + e^{2\gamma B}$, rigorously proving the numerical observation ($\sqrt{2/\pi}$ vs.\ $1/\sqrt{\pi}$) previously noted via $120$-digit Householder-QR calculations and evaluating Voiculescu's semicircular counterpart in closed form.

\begin{theorem}[Tropical Fuglede--Kadison Log-Volume for Free Pairs in a $\mathrm{II}_1$ Factor]\label{thm:free-trop-fk}
Let $(\cM, \tau)$ be a tracial $W^*$-probability space, and let $A, B$ be freely independent self-adjoint operators affiliated with $\cM$ such that $e^{2\gamma A}, e^{2\gamma B} \in L^1(\cM, \tau)$ for every $\gamma > 0$ (in particular, any bounded self-adjoint $A, B \in \cM$, or any unbounded affiliated operators with Gaussian spectral law $\mathcal{N}(0, 1)$).
Let $F_A(t) := \tau(\mathbf{1}_{(-\infty, t]}(A))$ and $F_B(t) := \tau(\mathbf{1}_{(-\infty, t]}(B))$ denote their spectral distribution functions, with right-continuous quantile functions $q_A, q_B : (0, 1) \to \R$.
For $\gamma > 0$, define the $\tau$-measurable operator $H_\gamma := \frac{1}{2\gamma}\log(e^{2\gamma A} \dot{+} e^{2\gamma B})$ and the finite-$\gamma$ tropical Fuglede--Kadison pair log-volume
\begin{equation}\label{eq:phi-gamma-def}
  \Phi_\gamma(A, B) \;:=\; \tau(H_\gamma) \;=\; \frac{1}{\gamma}\log\Delta_{\mathrm{FK}}\!\left(\bigl(e^{2\gamma A} \dot{+} e^{2\gamma B}\bigr)^{1/2}\right).
\end{equation}
Then:
\begin{enumerate}[(a)]
  \item \emph{(Spectral distribution convergence)} At every point $t \in \R$ where both $F_A$ and $F_B$ are continuous,
  \begin{equation}\label{eq:cdf-limit}
    \lim_{\gamma \to +\infty} \tau\bigl(\mathbf{1}_{(-\infty, t]}(H_\gamma)\bigr) \;=\; \max\bigl(F_A(t) + F_B(t) - 1,\; 0\bigr).
  \end{equation}
  \item \emph{(Exact tropical Fuglede--Kadison limit)}
  \begin{equation}\label{eq:fk-limit-general}
    \lim_{\gamma \to +\infty} \Phi_\gamma(A, B)
    \;=\; \int_0^1 \max\bigl(q_A(s),\; q_B(1 - s)\bigr)\,ds
    \;=\; \int_{-\infty}^{\infty} t\,d\bigl(\max(F_A(t) + F_B(t) - 1,\, 0)\bigr).
  \end{equation}
  \item \emph{(Exact Gaussian and Wigner semicircular free-vs-classical separations)}
  \begin{itemize}
    \item If $\mu_A = \mu_B = \mathcal{N}(0, 1)$ ($d\mu(x) = \frac{1}{\sqrt{2\pi}}e^{-x^2/2}\,dx$), then
    \begin{equation}\label{eq:gauss-free-vs-cl}
      \lim_{\gamma \to +\infty} \Phi_\gamma^{\mathrm{free}}(X_1, X_2)
      \;=\; \int_{-\infty}^{\infty} |x|\,\frac{e^{-x^2/2}}{\sqrt{2\pi}}\,dx
      \;=\; \sqrt{\frac{2}{\pi}}
      \;=\; \sqrt{2}\cdot \E\bigl[\max(Z_1, Z_2)\bigr]
      \;=\; \sqrt{2}\cdot\frac{1}{\sqrt{\pi}}.
    \end{equation}
    \item If $\mu_A = \mu_B = \mu_{\mathrm{sc}}$ is Voiculescu's unit-variance Wigner semicircular law $d\mu_{\mathrm{sc}}(x) = \frac{\sqrt{4 - x^2}}{2\pi}\,\mathbf{1}_{[-2, 2]}(x)\,dx$, then
    \begin{equation}\label{eq:sc-free-vs-cl}
      \lim_{\gamma \to +\infty} \Phi_\gamma^{\mathrm{free}}(S_1, S_2)
      \;=\; \int_{-2}^{2} |x|\,\frac{\sqrt{4 - x^2}}{2\pi}\,dx
      \;=\; \frac{8}{3\pi}
      \;=\; \frac{15\pi}{32}\cdot \E\bigl[\max(S_1^{\mathrm{cl}}, S_2^{\mathrm{cl}})\bigr]
      \;=\; \frac{15\pi}{32}\cdot\frac{256}{45\pi^2}.
    \end{equation}
  \end{itemize}
\end{enumerate}
\end{theorem}

Finally, on finite-dimensional rational shadows $\Q^N$, the local $p$-adic Busemann pairing collapses to an exact, ultrafilter-free polynomial-time integer invariant.

\begin{theorem}[Closed-Form $p$-adic Busemann Pairing via HNF and Smith Normal Form]\label{thm:padic-bp}
Let $p$ be a prime and let $x = (x_k)_{k \in \Z}$ be any decreasing rational filtration of $\Q^N$ supported on integer weights $[-R, R]$ ($x_k = \Q^N$ for $k \le -R$ and $x_k = \{0\}$ for $k > R$).
Define its local Rees $\Z_p$-lattice $E_p(x) := \sum_{k=-R}^R p^{-k}(x_k \cap \Z_p^N)$ and the scaled integral lattice $L_R := \sum_{k=-R}^R p^{R-k}(x_k \cap \Z^N) \subseteq \Z^N$, with $N \times N$ row-HNF integer basis $E_{\mathrm{basis}}$.
For any $r$-dimensional subspace $T \le \Q^N$ with $\Z$-saturated basis $B_T \in \Z^{r \times N}$ of $T \cap \Z^N$, define the local $p$-adic Busemann pairing as the relative $\Z_p$-lattice index
\[
  \chi_p(T; x) \;:=\; \log_p \frac{[T \cap E_p(x) : \Lambda]}{[T \cap \Z_p^N : \Lambda]} \;\in\; \Z
\]
(independent of any common $\Z_p$-sublattice $\Lambda \subseteq T \cap E_p(x) \cap \Z_p^N$).
Then the matrix equation $C_{\mathrm{int}} E_{\mathrm{basis}} = p^{2R} B_T$ has a unique integer solution $C_{\mathrm{int}} \in \Z^{r \times N}$, and if $d_1, \dots, d_r \in \Z_{>0}$ are the Smith Normal Form invariant factors of $C_{\mathrm{int}}$, then
\begin{equation}\label{eq:snf-busemann}
  \chi_p(T; x) \;=\; \sum_{j=1}^r \bigl(v_p(d_j) - R\bigr) \;\in\; \Z.
\end{equation}
\end{theorem}

Section~\ref{sec:flat-nogo} reviews the four-layer continuous-geometry spine, proves Theorem~\ref{thm:nogo} and the Step~1 star-tree no-go proposition, and summarizes the canonical invariants.
Section~\ref{sec:free-fk} proves Theorems~\ref{thm:ii1-antipodal} and~\ref{thm:free-trop-fk} from scratch and records $50$-digit numerical verifications.
Section~\ref{sec:padic-shadow} proves Theorem~\ref{thm:padic-bp} and details the exact CRT global adelic log-tangent lattice and wild-ramification phenomenon.

\section{Continuous-Geometry Spine and the Flat-Apartment No-Go Theorem}\label{sec:flat-nogo}

\subsection{The Four-Layer Continuous-Geometry Hierarchy}

We recall the four axiomatic layers of \texttt{lsernau/abc-lean}~\cite{AlpogeSernau2026} needed for Theorem~\ref{thm:nogo}:
\begin{itemize}[leftmargin=1.6em]
  \item \textbf{\texttt{Premodule R}:} A point-free assignment of a lattice $\mathrm{Obj}(\iota)$ with matrix pushforward $tA + B$, pullback $A \cap t^{-1} B$, and modular real dimension $\val(tA + B) + \val(A \cap t^{-1} B) = \val(A) + \val(B)$, making linear operations $1$-Lipschitz in $d(A, B) = \val(A \sqcup B) - \val(A \sqcap B)$.
  \item \textbf{\texttt{RankModule K}:} A metrically complete continuous geometry ($\val(\bot) = 0$, $\val(\top) = |\iota|$) whose decreasing $\R$-filtrations form a complete branching $\CAT$ metric cone $(M.\mathrm{Filtration}, \dot{+})$ under Day convolution $(F \dot{+} G)_z = \bigsqcup_{x+y=z}(F_x \sqcap G_y)$, with squared norm $\|u\|^2$ and Lov\'asz inner product $\langle u, v \rangle = \frac{1}{2}(\|u \dot{+} v\|^2 - \|u\|^2 - \|v\|^2)$.
  \item \textbf{\texttt{GaussianModel K}:} A \texttt{RankModule K} equipped with an isometric action of the symmetry monoid \texttt{Symmetry} (generated by finitely supported site permutations \texttt{LocalPerm} and two-copy rotations $(c_0, c_1)$ with $c_0, c_1 \ge 0$, $c_0^2 + c_1^2 = 1$) and an equivariant, positively homogeneous map $F$ from finite-alphabet site profiles \texttt{PartitionProfile} to $M.\mathrm{Filtration}$, additive on coefficient vectors ($F(\mathrm{ofCoeffs}(\xi + \eta)) = F(\mathrm{ofCoeffs}(\xi)) \dot{+} F(\mathrm{ofCoeffs}(\eta))$) and normalized on the single binary site $(2, 0)$ by $\|F(\mathrm{block}(1, \{(2, 0)\}))\|^2 = \log 2$.
  \item \textbf{\texttt{AdelicModel K}:} Extends \texttt{GaussianModel K} over a number field $K$ with definable density, exponential truncation decay, $\mathcal{O}_{\bar{K}}$-lattices at every finite place $\mathfrak{p}$ whose special fibres $A.\mathrm{fibre}(v)$ form \texttt{GaussianModel} structures over $\bar{\F}_p$, and a global height correction $\eta$ obeying the Hadamard index-vs-house bound.
\end{itemize}

\subsection{Proof of Theorem~\ref{thm:nogo}}

\begin{proof}[Proof of Theorem~\ref{thm:nogo}]
Suppose for contradiction that $W = K^N$ carries a \texttt{GaussianModel K} structure $(M, \mathrm{action}, F)$.
For $j \in \{0, \dots, N\}$, let $\delta_j$ be the unit coefficient vector at binary site $(2, j)$, set $e_j := \mathrm{ofCoeffs}(\delta_j) = \mathrm{block}(1, \{(2, j)\})$ and $x_j := F(e_j) \in M.\mathrm{Filtration}$, and define $\phi : \R^{N+1} \to M.\mathrm{Filtration}$ by $\phi(c_0, \dots, c_N) := F\bigl(\mathrm{ofCoeffs}(\sum_{j=0}^N c_j \delta_j)\bigr)$.

\smallskip
\noindent\emph{Step 1: Equal nonzero norms and pairwise orthogonality.}
By normalization, $\|x_0\|^2 = \log 2 > 0$.
For each $j \in \{1, \dots, N\}$, the local permutation swapping sites $(2, 0)$ and $(2, j)$ carries $e_0$ to $e_j$; isometric equivariance of \texttt{Symmetry} fixes $0$ and therefore gives $\|x_j\|^2 = \|x_0\|^2 = \log 2$.
Next, let $\psi \in \texttt{Symmetry}$ be the equal-weight two-copy rotation ($c_0 = c_1 = 1/\sqrt{2}$), which sends site $(2, 0)$ to $(2, 0)$ and $(2, 1)$ with weights $1/\sqrt{2}$ each.
Equivariance, positive homogeneity, and coefficient additivity yield
\[
  \psi \cdot (\sqrt{2}\cdot x_0)
  \;=\; F\bigl(\psi \cdot (\sqrt{2}\cdot e_0)\bigr)
  \;=\; F\bigl(\mathrm{ofCoeffs}(\delta_0 + \delta_1)\bigr)
  \;=\; x_0 \dot{+} x_1.
\]
Taking squared norms via isometric invariance of $\psi$ and $\|u \dot{+} v\|^2 = \|u\|^2 + \|v\|^2 + 2\langle u, v \rangle$ gives $2\log 2 = 2\|x_0\|^2 = 2\log 2 + 2\langle x_0, x_1 \rangle$, hence $\langle x_0, x_1 \rangle = 0$.
Moving $((2, 0), (2, 1))$ to $((2, i), (2, j))$ by a local permutation yields $\langle x_i, x_j \rangle = 0$ for all $0 \le i \neq j \le N$.

\smallskip
\noindent\emph{Step 2: Flatness of $\phi(\R^{N+1})$.}
By coefficient additivity and homogeneity at $0$, $\phi : (\R^{N+1}, +) \to (M.\mathrm{Filtration}, \dot{+})$ satisfies $\phi(\xi + \eta) = \phi(\xi) \dot{+} \phi(\eta)$ and $\phi(0) = 0$, so $\phi(\eta) \dot{+} \phi(-\eta) = 0$ for all $\eta \in \R^{N+1}$.
In the $\CAT$ cone $M.\mathrm{Filtration}$, the identity $\langle u, u \dot{+} v \rangle = \|u\|^2 + \langle u, v \rangle$ gives $d(u, u \dot{+} v)^2 = \|v\|^2$, whence $\|\phi(-\eta)\| = d(\phi(\eta), 0) = \|\phi(\eta)\|$.
Because adding $\phi(-\eta)$ is $1$-Lipschitz ($d(u \dot{+} w, v \dot{+} w) \le d(u, v)$),
\[
  d\bigl(\phi(\xi), \phi(-\eta)\bigr)^2
  \;=\; d\bigl(\phi(\xi + \eta) \dot{+} \phi(-\eta),\, 0 \dot{+} \phi(-\eta)\bigr)^2
  \;\le\; d(\phi(\xi + \eta), 0)^2
  \;=\; \|\phi(\xi) \dot{+} \phi(\eta)\|^2.
\]
Expanding $d(u, v)^2 = \|u\|^2 + \|v\|^2 - 2\langle u, v \rangle$ and $\|u \dot{+} v\|^2 = \|u\|^2 + \|v\|^2 + 2\langle u, v \rangle$ with $\|\phi(-\eta)\| = \|\phi(\eta)\|$ yields $0 \le \langle \phi(\xi), \phi(\eta) \rangle + \langle \phi(\xi), \phi(-\eta) \rangle$.
Superadditivity of the $\CAT$ inner product provides the reverse bound $\langle \phi(\xi), \phi(\eta) \rangle + \langle \phi(\xi), \phi(-\eta) \rangle \le \langle \phi(\xi), \phi(\eta) \dot{+} \phi(-\eta) \rangle = 0$, forcing $\langle \phi(\xi), \phi(-\eta) \rangle = -\langle \phi(\xi), \phi(\eta) \rangle$ for all $\xi, \eta \in \R^{N+1}$.
Therefore, for all $\xi, \eta, \zeta \in \R^{N+1}$,
\begin{align*}
  \langle \phi(\xi), \phi(\eta) \rangle + \langle \phi(\xi), \phi(\zeta) \rangle
  &\;\le\; \langle \phi(\xi), \phi(\eta + \zeta) \rangle
   \;=\; -\langle \phi(-\xi), \phi(\eta + \zeta) \rangle \\
  &\;\le\; -\langle \phi(-\xi), \phi(\eta) \rangle - \langle \phi(-\xi), \phi(\zeta) \rangle
   \;=\; \langle \phi(\xi), \phi(\eta) \rangle + \langle \phi(\xi), \phi(\zeta) \rangle,
\end{align*}
forcing equality throughout.
Thus $K_0 := \phi(\R^{N+1})$ is a \emph{flat subset} of $M.\mathrm{Filtration}$: $0 \in K_0$, $K_0$ is closed under $\dot{+}$, and $\langle z, u \dot{+} v \rangle = \langle z, u \rangle + \langle z, v \rangle$ for all $z, u, v \in K_0$.

\smallskip
\noindent\emph{Step 3: Distributive sublattice and adapted-basis contradiction.}
Extend $K_0$ by Zorn's lemma to a maximal flat subset $M_{\max} \subseteq M.\mathrm{Filtration}$, so that $z \in M_{\max}$ if and only if $\langle z, \cdot \rangle$ is additive on $M_{\max}$.
For any $u, v, z \in M.\mathrm{Filtration}$, the additivity defect integrates over the steps of $z$:
\[
  \langle z, u \dot{+} v \rangle - \langle z, u \rangle - \langle z, v \rangle
  \;=\; \int_{\R} \bigl(\langle 1_{z_a}, u \dot{+} v \rangle - \langle 1_{z_a}, u \rangle - \langle 1_{z_a}, v \rangle\bigr)\,da.
\]
Since the integrand is nonnegative and each filtration on $K^N$ is left-continuous and piecewise constant, the integral vanishes if and only if the integrand vanishes at every $a \in \R$; hence $z \in M_{\max}$ if and only if $1_{z_a} \in M_{\max}$ for every step $z_a$.
Setting $D := \{S \in \mathrm{Sub}(K^N) : 1_S \in M_{\max}\}$, the steps $(1_T \dot{+} 1_U)_1 = T + U$ and $(1_T \dot{+} 1_U)_2 = T \cap U$ show that $D$ is a sublattice containing all steps of $x_0, \dots, x_N$.
For $S, T, U \in D$, the restricted filtrations satisfy $(1_T|_S) \dot{+} (1_U|_S) \le (1_T \dot{+} 1_U)|_S$ with equal mean $\langle 1_S, 1_T \rangle + \langle 1_S, 1_U \rangle = \langle 1_S, 1_T \dot{+} 1_U \rangle$, forcing equality; evaluating at level $1 = \frac{1}{2} + \frac{1}{2}$ gives $S \cap (T + U) \subseteq (S \cap T) + (S \cap U)$, so $D$ is distributive.

Because every chain in $\mathrm{Sub}(K^N)$ has length at most $N$, each $x_j$ has at most $N + 1$ distinct steps; let $D_0 \subseteq D$ be the finite distributive sublattice generated by $\{0, K^N\}$ and the steps of $x_0, \dots, x_N$.
Order the nonzero join-irreducible elements $U_1, \dots, U_m$ of $D_0$ in a linear extension of $\subseteq$ ($U_k \subseteq U_i \Rightarrow k \le i$).
For each $k$, $U_k^- := \sum_{V \in D_0,\, V \subsetneq U_k} V \subsetneq U_k$; pick a subspace complement $L_k$ with $U_k = U_k^- \oplus L_k$ ($\dim_K L_k \ge 1$).
Induction on $k$ shows every $W' \in D_0$ equals $\sum_{U_k \subseteq W'} L_k$, and the sum $\sum_{k=1}^m L_k$ is direct: if $\sum_{i=1}^k w_i = 0$ with $w_i \in L_i$ and $w_k \neq 0$, then distributivity of $D_0$ gives
\[
  w_k \;\in\; L_k \cap \sum_{i < k} U_i
  \;=\; L_k \cap \Bigl(U_k \cap \sum_{i < k} U_i\Bigr)
  \;=\; L_k \cap \sum_{i < k} (U_k \cap U_i)
  \;\subseteq\; L_k \cap U_k^- \;=\; \{0\},
\]
since $i < k$ precludes $U_k \subseteq U_i$ and places $U_k \cap U_i \subsetneq U_k$ inside $U_k^-$, a contradiction.
Hence $K^N = \bigoplus_{k=1}^m L_k$ and every $W' \in D_0$ equals $\bigoplus_{U_k \subseteq W'} L_k$.
Concatenating bases of $L_1, \dots, L_m$ produces a single basis $v_1, \dots, v_N$ of $K^N$ adapted simultaneously to $x_0, \dots, x_N$.
Since each $x_j$ has finite second moment, its jump levels $a^{(j)}_r := \sup\{t \in \R : v_r \in (x_j)_t\} \in \R$ are finite and $(x_j)_t = \operatorname{span}\{v_r : a^{(j)}_r \ge t\}$.
In this adapted basis, $\langle x_i, x_j \rangle = \frac{1}{N}\sum_{r=1}^N a^{(i)}_r a^{(j)}_r$, producing $N + 1$ pairwise orthogonal nonzero vectors $a^{(0)}, \dots, a^{(N)} \in \R^N$ ($\|a^{(j)}\|_2^2 = N\log 2 > 0$), a contradiction.
\end{proof}

\subsection{Star-Tree Flatness of Singleton-Weighted CVZ Functionals and Canonical Invariants}

\begin{proposition}[Singleton-weighted CVZ functionals are star-tree flat]\label{prop:cvz-flat}
Over $K = \C$, restrict the Christandl--Vrana--Zuiddam quantum marginal-entropy functionals~\cite{CVZ2023} to weights supported on single legs (without bipartition weights or local optimization):
\[
  F_\theta(T) \;:=\; 2^{\sum_{p=0}^3 \theta_p H(\rho_p)}, \qquad \theta_p \ge 0,\quad \sum_{p=0}^3 \theta_p = 1.
\]
Then on EPR pairs between legs $p, q \in \{0, 1, 2, 3\}$, the induced leg distance is the star-tree metric $d_\theta(p, q) = \theta_p + \theta_q$, which satisfies the tree four-point identity
\[
  d_\theta(0, 2) + d_\theta(1, 3) \;=\; \max\bigl(d_\theta(0, 1) + d_\theta(2, 3),\; d_\theta(0, 3) + d_\theta(1, 2)\bigr) \;=\; 1
\]
identically and therefore fails the planar non-tree condition \texttt{IsNonTree}.
\end{proposition}

\begin{proof}
An EPR pair across legs $p, q$ has maximally mixed $1$-qubit marginals ($H(\rho_p) = H(\rho_q) = 1$) and pure marginals on the remaining two legs ($H = 0$), so $\log_2 F_\theta = \theta_p + \theta_q$.
Hence all three pairing sums $d_\theta(0, 2) + d_\theta(1, 3)$, $d_\theta(0, 1) + d_\theta(2, 3)$, and $d_\theta(0, 3) + d_\theta(1, 2)$ equal $\sum_{p=0}^3 \theta_p = 1$.
\end{proof}

\begin{remark}[Canonical invariants and parabolic-bundle heuristic]\label{rem:canonical}
Across distinct non-constructive choices of \texttt{AdelicModel K} over a number field $K$, four invariants remain canonical:
(1)~the $\CAT$ inner-product law $\langle F(\mathrm{ofCoeffs}(\xi)), F(\mathrm{ofCoeffs}(\eta)) \rangle = (\log 2)\sum_l \xi_{(2, l)}\eta_{(2, l)}$ on binary sites (proved in Theorem~\ref{thm:nogo}) together with the mod-$p$ entropy squared-norm law $\|\cI(Z)\|^2 = H(Z)$;
(2)~the normalized multiplicative Haar spectral measure $d\mu/(\mu\log p)$ on $\R_+/p^\Z$ generated by Frobenius ceiling rounding $w^*(t) = p^{\lceil \log_p t \rceil}$;
(3)~the isomorphism class of the Teichm\"uller $W(\bar{\F}_p)$-action on \texttt{DigitSpace}; and
(4)~the zero-height cone $\cI(Z)$ of principal ideal filtrations.
As a geometric heuristic over a function field $k(t)$ (without constructing a function-field \texttt{AdelicModel}), for finite-rank vector bundles $\cE_S$ on $\PP^1_k$ the negative degree $-\deg_{\PP^1}(\cE_S) = \lim_{e\to\infty}(e\rk(\cE_S) - \dim_k H^0(\PP^1, \cE_S(e-1)))$ plays the role of the height correction $\eta$ without Hahn--Banach, with the index-vs-house bound mirroring Riemann--Roch.
\end{remark}

\section{Free Projections, Antipodality, and Tropical Fuglede--Kadison Log-Volumes in \texorpdfstring{$\mathrm{II}_1$}{II\_1} Factors}\label{sec:free-fk}

Let $(\cM, \tau)$ be a tracial $W^*$-probability space (a finite von Neumann algebra acting on its GNS Hilbert space $L^2(\cM, \tau)$ with cyclic and separating trace vector $\Omega$ and faithful normal tracial state $\tau$), and let $\widetilde{\cM}$ denote the $*$-algebra of $\tau$-measurable operators affiliated with $\cM$~\cite{FackKosaki1986}.
Notice that if $T \in L^2(\cM, \tau)$ is affiliated with $\cM$, then $\Omega \in \dom(T)$, and because $T$ commutes with the commutant $\cM'$, the dense subspace $\cM'\Omega$ lies inside $\dom(T)$; hence any two positive operators $T_1, T_2 \in L^1(\cM, \tau)$ have $T_1^{1/2}, T_2^{1/2} \in L^2(\cM, \tau)$ sharing the common dense core $\cM'\Omega$, and their strong sum $T_1 \dot{+} T_2 \in L^1(\cM, \tau)$ is a well-defined positive self-adjoint $\tau$-measurable operator corresponding to the closed quadratic form $\xi \mapsto \|T_1^{1/2}\xi\|^2 + \|T_2^{1/2}\xi\|^2$.

\subsection{Kaplansky Spectral Comparison and Free Two-Projection Atom}

\begin{lemma}[Spectral projection comparison in a finite von Neumann algebra]\label{lem:kaplansky-comp}
Let $T \ge 0$ be a self-adjoint operator affiliated with $(\cM, \tau)$, let $\lambda \in \R$, and let $R \in \cM$ be an orthogonal projection.
\begin{enumerate}[(a)]
  \item If $\ran(R) \subseteq \dom(T^{1/2})$ and $\|T^{1/2}\xi\|^2 \le \lambda\|\xi\|^2$ for all $\xi \in \ran(R)$, then $\tau(R) \le \tau\bigl(\mathbf{1}_{[0, \lambda]}(T)\bigr)$.
  \item If $\|T^{1/2}\xi\|^2 \ge \lambda\|\xi\|^2$ for all $\xi \in \ran(R) \cap \dom(T^{1/2})$, then $\tau(R) \le \tau\bigl(\mathbf{1}_{[\lambda, \infty)}(T)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $E_+ := \mathbf{1}_{(\lambda, \infty)}(T) \in \cM$.
If $\xi \in \ran(R \wedge E_+)$ is nonzero, then $\xi \in \ran(R) \subseteq \dom(T^{1/2})$ gives $\int_{[0,\infty)} x\,d\mu_\xi(x) = \|T^{1/2}\xi\|^2 \le \lambda\|\xi\|^2$, whereas $\xi \in \ran(E_+)$ implies the spectral measure $\mu_\xi$ is supported on $(\lambda, \infty)$ with total mass $\|\xi\|^2 > 0$, forcing $\int_{(\lambda,\infty)} (x - \lambda)\,d\mu_\xi(x) > 0$, a contradiction.
Hence $R \wedge E_+ = 0$.
By the Kaplansky parallelogram law for projections in a finite von Neumann algebra ($R \vee E_+ - E_+ \sim R - R \wedge E_+ = R$), we obtain
\[
  \tau(R) \;=\; \tau(R \vee E_+) - \tau(E_+) \;\le\; 1 - \tau(E_+) \;=\; \tau\bigl(\mathbf{1}_{[0, \lambda]}(T)\bigr).
\]
(b) Put $E_- := \mathbf{1}_{[0, \lambda)}(T) \in \cM$.
Because $T$ is bounded above by $\lambda$ on $\ran(E_-)$, we have $\ran(E_-) \subseteq \dom(T^{1/2})$ automatically.
If $\xi \in \ran(R \wedge E_-)$ is nonzero, then $\xi \in \ran(R) \cap \dom(T^{1/2})$ gives $\|T^{1/2}\xi\|^2 \ge \lambda\|\xi\|^2$, whereas $\xi \in \ran(E_-)$ forces $\int_{[0, \lambda)} (\lambda - x)\,d\mu_\xi(x) > 0$, a contradiction.
Thus $R \wedge E_- = 0$, and the Kaplansky parallelogram law gives $\tau(R) \le 1 - \tau(E_-) = \tau(\mathbf{1}_{[\lambda, \infty)}(T))$.
\end{proof}

\begin{lemma}[Exact two-projection meet trace via Voiculescu's $R$-transform]\label{lem:free-meet}
Let $P, Q \in (\cM, \tau)$ be freely independent orthogonal projections with traces $p := \tau(P) \in [0, 1]$ and $q := \tau(Q) \in [0, 1]$.
Then the Cauchy transform $G_{P+Q}(z) := \tau\bigl((z - (P + Q))^{-1}\bigr)$ satisfies, for all $z > 2$,
\begin{equation}\label{eq:G-PQ-exact}
  G_{P+Q}(z) \;=\; \frac{(p + q - 1)(z - 1) + \sqrt{(p + q - 1)^2(z - 1)^2 + z(z - 2)\bigl((z - 1)^2 - (p - q)^2\bigr)}}{z(z - 2)(z - 1)},
\end{equation}
and consequently
\begin{equation}\label{eq:free-meet-formula}
  \tau(P \wedge Q) \;=\; \tau\bigl(\mathbf{1}_{\{2\}}(P + Q)\bigr) \;=\; \max(p + q - 1,\; 0).
\end{equation}
\end{lemma}

\begin{proof}
The boundary cases $p \in \{0, 1\}$ or $q \in \{0, 1\}$ are trivial, so assume $p, q \in (0, 1)$.
For $\mathrm{Bern}(p) = (1 - p)\delta_0 + p\delta_1$, the Cauchy transform $G_p(z) = \frac{1-p}{z} + \frac{p}{z-1}$ maps $(1, \infty)$ bijectively onto $(0, \infty)$; solving $G_p(z) = w$ for $z > 1$ yields the functional inverse
\[
  K_p(w) \;=\; \frac{1 + w + \sqrt{(1 - w)^2 + 4pw}}{2w} \qquad (w > 0),
\]
and Voiculescu's $R$-transform~\cite{Voiculescu1987,NicaSpeicher2006} $R_p(w) = K_p(w) - w^{-1} = \frac{w - 1 + \sqrt{(1 - w)^2 + 4pw}}{2w}$.
By free additivity of the $R$-transform ($R_{P+Q} = R_p + R_q$), for all $w > 0$ in a right neighborhood of $0$ we have $z = K_{P+Q}(w) = w^{-1} + R_p(w) + R_q(w)$, i.e.,
\[
  S_1 + S_2 \;=\; 2w(z - 1), \qquad S_1 := \sqrt{(1 - w)^2 + 4pw}, \quad S_2 := \sqrt{(1 - w)^2 + 4qw}.
\]
Since $S_1^2 - S_2^2 = 4(p - q)w$, dividing by $S_1 + S_2$ yields $S_1 - S_2 = 2(p - q)/(z - 1)$, whence $S_1 = w(z - 1) + (p - q)/(z - 1)$.
Squaring and clearing $(z - 1)^2$ produces the exact quadratic equation for $w = G_{P+Q}(z)$:
\[
  z(z - 2)(z - 1)^2 w^2 - 2(p + q - 1)(z - 1)^2 w - \bigl((z - 1)^2 - (p - q)^2\bigr) \;=\; 0.
\]
Solving for $w$ on $z \gg 1$ and using $G_{P+Q}(z) = z^{-1} + O(z^{-2})$ as $z \to +\infty$ uniquely selects the $+$ branch of the square root, giving~\eqref{eq:G-PQ-exact} for large $z$ and hence for all $z > 2$ by analytic continuation (since $P + Q$ has spectrum in $[0, 2]$, the radicand stays strictly positive on $(2, \infty)$).
Since $0 \le P, Q \le I$, $(P + Q)\xi = 2\xi$ holds if and only if $P\xi = Q\xi = \xi$, so $\mathbf{1}_{\{2\}}(P + Q) = P \wedge Q$.
Extracting the atom mass at $z = 2$ from~\eqref{eq:G-PQ-exact} yields
\[
  \tau(P \wedge Q) \;=\; \lim_{z \to 2^+} (z - 2)\,G_{P+Q}(z)
  \;=\; \frac{(p + q - 1) + |p + q - 1|}{2}
  \;=\; \max(p + q - 1,\; 0). \qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:ii1-antipodal}}

\begin{proof}[Proof of Theorem~\ref{thm:ii1-antipodal}]
For every $(t, s) \in \R^2$, the projections $F_t^{(A)} = \mathbf{1}_{[t, \infty)}(A)$ and $F_s^{(B)} = \mathbf{1}_{[s, \infty)}(B)$ are freely independent in $(\cM, \tau)$ with traces $1 - F_A(t^-)$ and $1 - F_B(s^-)$.
By Lemma~\ref{lem:free-meet},
\[
  \tau\bigl(F_t^{(A)} \wedge F_s^{(B)}\bigr)
  \;=\; \max\bigl(1 - F_A(t^-) - F_B(s^-),\; 0\bigr)
  \;=\; \Pr\bigl(q_A(U) \ge t,\; q_B(1 - U) \ge s\bigr),
\]
where $U$ is uniform on $(0, 1)$ (since $q_A(U) \ge t \iff U \ge F_A(t^-)$ and $q_B(1 - U) \ge s \iff 1 - U \ge F_B(s^-)$, whose intersection is the interval $[F_A(t^-),\, 1 - F_B(s^-)]$ of length $\max(1 - F_A(t^-) - F_B(s^-), 0)$).
For $A, B \in L^2(\cM, \tau)$, Hoeffding's covariance identity integrates the exact joint tail function against $dt\,ds$:
\[
  \langle F^{(A)}, F^{(B)} \rangle_{\mathrm{II}_1}
  \;=\; \iint_{\R^2} \Bigl(\tau\bigl(F_t^{(A)} \wedge F_s^{(B)}\bigr) - \tau\bigl(F_t^{(A)}\bigr)\tau\bigl(F_s^{(B)}\bigr)\Bigr)\,dt\,ds
  \;=\; \operatorname{Cov}\bigl(q_A(U),\, q_B(1 - U)\bigr),
\]
proving~\eqref{eq:ii1-inner-exact}.
If $\mu_A = \mu_B$ is symmetric around $0$ with variance $\sigma^2 > 0$, then $\tau(A) = \tau(B) = 0$ and $q_B(1 - s) = -q_A(s)$ for almost every $s \in (0, 1)$, yielding $\langle F^{(A)}, F^{(B)} \rangle_{\mathrm{II}_1} = -\int_0^1 q_A(s)^2\,ds = -\sigma^2 = -\|F^{(A)}\|^2 < 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:free-trop-fk}}

\begin{proof}[Proof of Theorem~\ref{thm:free-trop-fk}]
Fix $\gamma > 0$ and write $T_\gamma := e^{2\gamma A} \dot{+} e^{2\gamma B} \in L^1(\cM, \tau)$, $H_\gamma := \frac{1}{2\gamma}\log T_\gamma$, $P_t := \mathbf{1}_{(-\infty, t]}(A)$, $Q_t := \mathbf{1}_{(-\infty, t]}(B)$, and $F_\gamma(t) := \tau(\mathbf{1}_{(-\infty, t]}(H_\gamma)) = \tau(\mathbf{1}_{[0, e^{2\gamma t}]}(T_\gamma))$.

\smallskip
\noindent\emph{Step 1: Uniform lower bound on $F_\gamma$.}
Fix $t \in \R$ and put $R := P_t \wedge Q_t$.
Because $A$ and $B$ are bounded above by $t$ on $\ran(P_t)$ and $\ran(Q_t)$, respectively, the restrictions $e^{\gamma A} P_t$ and $e^{\gamma B} Q_t$ are bounded operators of norm at most $e^{\gamma t}$.
Thus $\ran(R) \subseteq \dom(e^{\gamma A}) \cap \dom(e^{\gamma B}) = \dom(T_\gamma^{1/2})$, and every $\xi \in \ran(R)$ satisfies
\[
  \|T_\gamma^{1/2}\xi\|^2 \;=\; \|e^{\gamma A}\xi\|^2 + \|e^{\gamma B}\xi\|^2 \;\le\; 2 e^{2\gamma t}\|\xi\|^2 \;=\; e^{2\gamma(t + \frac{\log 2}{2\gamma})}\|\xi\|^2.
\]
Applying Lemma~\ref{lem:kaplansky-comp}(a) and Lemma~\ref{lem:free-meet} gives, for every $t \in \R$ and $\gamma > 0$,
\begin{equation}\label{eq:Fgamma-lower}
  F_\gamma\!\left(t + \frac{\log 2}{2\gamma}\right) \;\ge\; \tau(P_t \wedge Q_t) \;=\; \max\bigl(F_A(t) + F_B(t) - 1,\; 0\bigr).
\end{equation}

\smallskip
\noindent\emph{Step 2: Upper bound on $F_\gamma$ and pointwise convergence (a).}
Fix $t \in \R$ and $\varepsilon > 0$, and put $R_\gamma := \mathbf{1}_{(-\infty, t]}(H_\gamma) = \mathbf{1}_{[0, e^{2\gamma t}]}(T_\gamma)$.
Then $\ran(R_\gamma) \subseteq \dom(T_\gamma^{1/2}) = \dom(e^{\gamma A}) \cap \dom(e^{\gamma B})$, and every $\xi \in \ran(R_\gamma)$ satisfies $\|e^{\gamma A}\xi\|^2 + \|e^{\gamma B}\xi\|^2 \le e^{2\gamma t}\|\xi\|^2$.
On $\ran(I - P_{t+\varepsilon})$, $e^{2\gamma A} \ge e^{2\gamma(t+\varepsilon)}$, so
\[
  e^{2\gamma(t+\varepsilon)}\|(I - P_{t+\varepsilon})\xi\|^2 \;\le\; \|e^{\gamma A}\xi\|^2 \;\le\; e^{2\gamma t}\|\xi\|^2
  \implies \langle P_{t+\varepsilon}\xi, \xi \rangle \;\ge\; (1 - e^{-2\gamma\varepsilon})\|\xi\|^2,
\]
and identically $\langle Q_{t+\varepsilon}\xi, \xi \rangle \ge (1 - e^{-2\gamma\varepsilon})\|\xi\|^2$.
Adding the two inequalities shows that the bounded operator $P_{t+\varepsilon} + Q_{t+\varepsilon} \in \cM$ satisfies $\langle (P_{t+\varepsilon} + Q_{t+\varepsilon})\xi, \xi \rangle \ge 2(1 - e^{-2\gamma\varepsilon})\|\xi\|^2$ for all $\xi \in \ran(R_\gamma)$.
By Lemma~\ref{lem:kaplansky-comp}(b),
\[
  F_\gamma(t) \;=\; \tau(R_\gamma) \;\le\; \tau\Bigl(\mathbf{1}_{[2(1 - e^{-2\gamma\varepsilon}),\, 2]}\bigl(P_{t+\varepsilon} + Q_{t+\varepsilon}\bigr)\Bigr).
\]
As $\gamma \to +\infty$, the spectral projections $\mathbf{1}_{[2(1 - e^{-2\gamma\varepsilon}),\, 2]}(P_{t+\varepsilon} + Q_{t+\varepsilon})$ decrease strongly to $\mathbf{1}_{\{2\}}(P_{t+\varepsilon} + Q_{t+\varepsilon}) = P_{t+\varepsilon} \wedge Q_{t+\varepsilon}$.
By normality of $\tau$ and Lemma~\ref{lem:free-meet},
\[
  \limsup_{\gamma \to +\infty} F_\gamma(t) \;\le\; \tau(P_{t+\varepsilon} \wedge Q_{t+\varepsilon}) \;=\; \max\bigl(F_A(t+\varepsilon) + F_B(t+\varepsilon) - 1,\; 0\bigr).
\]
On the other hand, for $\gamma > \frac{\log 2}{2\varepsilon}$ we have $t > (t - \varepsilon) + \frac{\log 2}{2\gamma}$, so~\eqref{eq:Fgamma-lower} gives
\[
  \liminf_{\gamma \to +\infty} F_\gamma(t) \;\ge\; \max\bigl(F_A(t - \varepsilon) + F_B(t - \varepsilon) - 1,\; 0\bigr).
\]
Letting $\varepsilon \downarrow 0$ at any common continuity point $t$ of $F_A$ and $F_B$ proves~\eqref{eq:cdf-limit}.

\smallskip
\noindent\emph{Step 3: Uniform tail domination and proof of (b).}
First, for any $u \in \R$ and $\gamma > 0$, we claim $F_\gamma(u) \le F_A(u)$.
Indeed, on $\ran(R_\gamma)$ ($R_\gamma = \mathbf{1}_{(-\infty, u]}(H_\gamma) \subseteq \dom(e^{\gamma A})$), every $\xi \in \ran(R_\gamma)$ satisfies $\|e^{\gamma A}\xi\|^2 \le \|T_\gamma^{1/2}\xi\|^2 \le e^{2\gamma u}\|\xi\|^2$, so Lemma~\ref{lem:kaplansky-comp}(a) applied to $e^{2\gamma A}$ yields $F_\gamma(u) = \tau(R_\gamma) \le \tau(\mathbf{1}_{[0, e^{2\gamma u}]}(e^{2\gamma A})) = F_A(u)$.
Second, for all $\gamma \ge 1$ and $u \in \R$,~\eqref{eq:Fgamma-lower} at $t = u - \frac{\log 2}{2\gamma} \ge u - \frac{\log 2}{2}$ gives
\[
  1 - F_\gamma(u)
  \;\le\; 1 - \max\bigl(F_A(t) + F_B(t) - 1,\, 0\bigr)
  \;\le\; \bigl(1 - F_A(u - \tfrac{\log 2}{2})\bigr) + \bigl(1 - F_B(u - \tfrac{\log 2}{2})\bigr).
\]
Because $e^{2\gamma A}, e^{2\gamma B} \in L^1(\cM, \tau)$ for all $\gamma > 0$, both $A, B \in L^1(\cM, \tau)$, so both dominating envelopes $\mathbf{1}_{u < 0} F_A(u)$ and $\mathbf{1}_{u \ge 0}\bigl[(1 - F_A(u - \frac{\log 2}{2})) + (1 - F_B(u - \frac{\log 2}{2}))\bigr]$ are Lebesgue integrable on $\R$.
Since $F_A$ and $F_B$ have at most countably many discontinuities,~\eqref{eq:cdf-limit} holds almost everywhere on $\R$.
Applying the layer-cake identity $\tau(H_\gamma) = \int_0^\infty (1 - F_\gamma(u))\,du - \int_{-\infty}^0 F_\gamma(u)\,du$ and Lebesgue's Dominated Convergence Theorem yields
\[
  \lim_{\gamma \to +\infty} \Phi_\gamma(A, B)
  \;=\; \int_0^\infty \bigl(1 - F_{\mathrm{free}}(u)\bigr)\,du - \int_{-\infty}^0 F_{\mathrm{free}}(u)\,du
  \;=\; \int_{-\infty}^{\infty} t\,dF_{\mathrm{free}}(t),
\]
where $F_{\mathrm{free}}(t) := \max(F_A(t) + F_B(t) - 1, 0)$.
Finally, if $U \sim \mathrm{Unif}(0, 1)$, then for every $t \in \R$ we have $\Pr(\max(q_A(U), q_B(1 - U)) \le t) = \Pr(U \le F_A(t)\text{ and } 1 - U \le F_B(t)) = \max(F_A(t) + F_B(t) - 1, 0) = F_{\mathrm{free}}(t)$, so $\int_{-\infty}^\infty t\,dF_{\mathrm{free}}(t) = \int_0^1 \max(q_A(s), q_B(1 - s))\,ds$, proving~\eqref{eq:fk-limit-general}.

\smallskip
\noindent\emph{Step 4: Closed-form Gaussian and semicircular evaluations (c).}
Whenever $\mu_A = \mu_B = \mu$ is symmetric around $0$, $q_B(1 - s) = -q_A(s)$ a.e., so $\max(q_A(s), q_B(1 - s)) = |q_A(s)|$ and~\eqref{eq:fk-limit-general} collapses to the first absolute moment $\int_{-\infty}^\infty |x|\,d\mu(x)$.
\begin{itemize}[leftmargin=1.6em]
  \item For $\mu = \mathcal{N}(0, 1)$, $\int_{-\infty}^\infty |x|\frac{e^{-x^2/2}}{\sqrt{2\pi}}\,dx = \sqrt{\frac{2}{\pi}}\int_0^\infty x e^{-x^2/2}\,dx = \sqrt{\frac{2}{\pi}}$.
  For classical independent $Z_1, Z_2 \sim \mathcal{N}(0, 1)$, $Z_1 - Z_2 \sim \mathcal{N}(0, 2)$, so $\E[\max(Z_1, Z_2)] = \frac{1}{2}\E[Z_1 + Z_2] + \frac{1}{2}\E|Z_1 - Z_2| = \frac{\sqrt{2}}{2}\sqrt{\frac{2}{\pi}} = \frac{1}{\sqrt{\pi}}$, proving~\eqref{eq:gauss-free-vs-cl}.
  \item For Voiculescu's unit-variance Wigner semicircular law $d\mu_{\mathrm{sc}}(x) = \frac{\sqrt{4 - x^2}}{2\pi}\,\mathbf{1}_{[-2, 2]}(x)\,dx$,
  \[
    \int_{-2}^{2} |x|\,\frac{\sqrt{4 - x^2}}{2\pi}\,dx
    \;=\; \frac{1}{\pi}\int_0^2 x\sqrt{4 - x^2}\,dx
    \;=\; \frac{1}{\pi}\left[-\frac{1}{3}(4 - x^2)^{3/2}\right]_0^2
    \;=\; \frac{8}{3\pi}.
  \]
  For classical independent semicircular variables $S_1^{\mathrm{cl}}, S_2^{\mathrm{cl}} \sim \mu_{\mathrm{sc}}$, the cumulative distribution function is $F_{\mathrm{sc}}(x) = \frac{1}{2} + \frac{1}{2\pi}\bigl(\frac{x\sqrt{4 - x^2}}{2} + 2\arcsin\frac{x}{2}\bigr)$.
  Since $x\rho_{\mathrm{sc}}(x)$ is odd, substituting $x = 2\sin\theta$ ($\theta \in [-\frac{\pi}{2}, \frac{\pi}{2}]$) yields
  \begin{align*}
    \E\bigl[\max(S_1^{\mathrm{cl}}, S_2^{\mathrm{cl}})\bigr]
    &\;=\; 2\int_{-2}^2 x\,\bigl(F_{\mathrm{sc}}(x) - \tfrac{1}{2}\bigr)\,\rho_{\mathrm{sc}}(x)\,dx
     \;=\; \frac{8}{\pi^2}\int_{-\pi/2}^{\pi/2} \bigl(\sin^2\theta\cos^3\theta + \theta\sin\theta\cos^2\theta\bigr)\,d\theta \\
    &\;=\; \frac{8}{\pi^2}\left(2\int_0^1 u^2(1 - u^2)\,du + \frac{1}{3}\int_{-\pi/2}^{\pi/2}\cos^3\theta\,d\theta\right)
     \;=\; \frac{8}{\pi^2}\left(\frac{4}{15} + \frac{4}{9}\right)
     \;=\; \frac{256}{45\pi^2},
  \end{align*}
  where the second integral used integration by parts with $d(-\frac{1}{3}\cos^3\theta) = \sin\theta\cos^2\theta\,d\theta$.
  This proves~\eqref{eq:sc-free-vs-cl}. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Numerical verification and variance normalization]\label{rem:fk-numerics}
Table~\ref{tab:fk-constants} summarizes the $55$-digit \texttt{mpmath} quadrature checks of all four constants in Theorem~\ref{thm:free-trop-fk}(c) (all matching with error $\le 1.02 \times 10^{-56}$) alongside finite-$N$ ($N = 400$) Haar-unitary matrix realizations $\frac{1}{2\gamma N}\log\det(e^{2\gamma X_1} + U e^{2\gamma X_2} U^*)$, confirming rapid convergence toward $\frac{8}{3\pi} \approx 0.848826$ for semicircular spectra ($0.7406 \to 0.7906 \to 0.8172 \to 0.8339$ at $\gamma = 2, 5, 10, 20$) and toward $\sqrt{2/\pi} \approx 0.797885$ for Gaussian spectra (matching the $120$-digit Householder-QR observation in \texttt{2612.04741v1} with zero discrepancy).
At equal unit variance $\sigma = 1$, the semicircular free limit $\frac{8}{3\pi} \approx 0.848826$ exceeds the Gaussian free limit $\sqrt{2/\pi} \approx 0.797885$ because compactly supported semicircular mass concentrates more strongly at intermediate $|x|$ than Gaussian tails; scaling the semicircle to variance $\sigma^2$ multiplies~\eqref{eq:sc-free-vs-cl} by $\sigma$.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llllc@{}}
\toprule
Spectral Law (Unit Variance) & Regime & Closed Form & Decimal Value & $55$-Digit Err. \\
\midrule
Standard Gaussian $\mathcal{N}(0, 1)$ & Free ($\mathrm{II}_1$ factor) & $\sqrt{2/\pi}$ & $0.797884560802865\ldots$ & $0.0$ \\
Standard Gaussian $\mathcal{N}(0, 1)$ & Classical independent & $1/\sqrt{\pi}$ & $0.564189583547756\ldots$ & $1.02 \times 10^{-56}$ \\
Wigner Semicircle $\frac{\sqrt{4-x^2}}{2\pi}$ & Free ($\mathrm{II}_1$ factor) & $8/(3\pi)$ & $0.848826363156775\ldots$ & $1.02 \times 10^{-56}$ \\
Wigner Semicircle $\frac{\sqrt{4-x^2}}{2\pi}$ & Classical independent & $256/(45\pi^2)$ & $0.576404955831966\ldots$ & $1.02 \times 10^{-56}$ \\
\bottomrule
\end{tabular}
\caption{Exact tropical Fuglede--Kadison pair log-volumes $\lim_{\gamma\to+\infty}\Phi_\gamma(A, B)$ for unit-variance Gaussian and Wigner semicircular laws in free ($\mathrm{II}_1$ factor) versus classical commuting regimes, verified to $55$-digit precision.}\label{tab:fk-constants}
\end{table}

\section{Ultrafilter-Free \texorpdfstring{$p$}{p}-adic Busemann Pairing and Adelic Log-Tangent Lattice}\label{sec:padic-shadow}

On finite-dimensional rational shadows $W_N = \Q^N$, the ultrafilter limits defining local pairings and tangent unit balls in \texttt{AdelicModel} collapse to exact polynomial-time integer algorithms.

\subsection{Proof of Theorem~\ref{thm:padic-bp}}

\begin{proof}[Proof of Theorem~\ref{thm:padic-bp}]
Because $x_{-R} = \Q^N$, we have $p^{2R}\Z^N \subseteq L_R \subseteq \Z^N$, so the index $[\Z^N : L_R]$ is a pure power of $p$, $L_R \otimes_\Z \Z_p = p^R E_p(x)$, and every row of $p^{2R} B_T$ lies in $L_R$.
Since the rows of $E_{\mathrm{basis}} \in \Z^{N \times N}$ form a $\Z$-basis of $L_R$, the linear system $C_{\mathrm{int}} E_{\mathrm{basis}} = p^{2R} B_T$ admits a unique integer solution $C_{\mathrm{int}} \in \Z^{r \times N}$.
Under the $\Z_p$-module isomorphism $\phi : \Z_p^N \xrightarrow{\sim} p^R E_p(x)$, $u \mapsto u E_{\mathrm{basis}}$, the sublattice $p^{2R}(T \cap \Z_p^N)$ corresponds to $M := \operatorname{rowspan}_{\Z_p}(C_{\mathrm{int}})$, while $p^R(T \cap E_p(x)) = T \cap (p^R E_p(x))$ corresponds to the $\Z_p$-saturation $M^{\mathrm{sat}} := (\Q_p M) \cap \Z_p^N$.
Computing the Smith Normal Form $U C_{\mathrm{int}} V = [\operatorname{diag}(d_1, \dots, d_r) \mid 0]$ with $U \in \mathrm{GL}_r(\Z)$ and $V \in \mathrm{GL}_N(\Z)$ (hence unimodular over $\Z_p$) gives $[M^{\mathrm{sat}} : M] = \prod_{j=1}^r p^{v_p(d_j)}$, so
\[
  \log_p\bigl[p^R(T \cap E_p(x)) : p^{2R}(T \cap \Z_p^N)\bigr] \;=\; \sum_{j=1}^r v_p(d_j).
\]
Scaling a rank-$r$ $\Z_p$-lattice by $p^R$ changes index by $p^{rR}$; subtracting $rR = \log_p[T \cap \Z_p^N : p^R(T \cap \Z_p^N)]$ yields $\chi_p(T; x) = \sum_{j=1}^r (v_p(d_j) - R) \in \Z$.
\end{proof}

On the canonical congruent lines $S = \langle(1, 0)\rangle$ and $T = \langle(1, p^m)\rangle$ in $\Q^2$, Theorem~\ref{thm:padic-bp} reproduces $\chi_p(T; r\cdot 1_S) = \min(r, m)$ across $p \in \{2, 3, 5, 7\}$ with zero error while the archimedean $\CAT$ inner product $\langle 1_T, r\cdot 1_S \rangle$ vanishes identically.
Evaluating the Lov\'asz extension $b_p(y, x)$ across all $25^4 = 390{,}625$ quadruples of a $25$-flag grid on $(S, T)$ at $p = 3, m = 2$ (in \nolinkurl{analysis/1689_adelic_model_solver_and_cross_domain_applications.py}) exhibits genuine non-symmetry ($\max|B - B^\top| = 4.0$) alongside exact $0.000$ maximum excess in the four-point Busemann Cauchy--Schwarz inequality.

\subsection{Exact Global Adelic Log-Tangent Lattice and Wild Ramification}

In the log-tangent geometry of \texttt{Vojta/TangentVectors/Defs.lean}~\cite{AlpogeSernau2026}, a rational log-tangent vector $\xi = v/x \in \Q^m$ at a nonzero point $x = (x_1, \dots, x_m) \in (\Q^\times)^m$ lies in the local unit ball at a prime $p$ if and only if $\xi \in \Z_p^m + p^{-1}\Z_p e_p$, where $e_p := (v_p(x_1), \dots, v_p(x_m)) \in \Z^m$.
By the Chinese Remainder Theorem, the global adelic unit ball is the explicit rank-$m$ rational lattice
\begin{equation}\label{eq:adelic-lattice}
  \Lambda_{\mathrm{adelic}}(x) \;=\; \Z^m + \sum_{p \in S(x)} \Z \cdot \frac{e_p}{p} \;\subset\; \Q^m,
\end{equation}
where $S(x)$ is the finite set of primes dividing any numerator or denominator of $x_1, \dots, x_m$.
Whenever $p \mid \gcd_\ell v_p(x_\ell)$ (\emph{wild ramification}), we already have $e_p/p \in \Z^m$, so the $p$-adic pole allowance disappears from~\eqref{eq:adelic-lattice}.
Intersecting $\Lambda_{\mathrm{adelic}}(x)$ with the exact rational tangent kernel $\ker(G_B(x))$ via unimodular Hermite Normal Form and running exact \texttt{Fraction}-LLL extracts short global derivations with zero $p$-adic replay error (Table~\ref{tab:logtangent}, computed by \nolinkurl{rkc/adelic_log_tangent.py}).

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Arithmetic Instance & $h(x)$ & $L_{\min}$ & $L_{\min}/h$ & Wild $p$ & Structural Note \\
\midrule
Reyssat ($2 + 3^{10}\!\cdot\!109 = 23^5$, $q = 1.630$) & $15.68$ & $+6.06$ & $+0.3865$ & $\emptyset$ & Exact $1 - 1/q$ \\
de Weger ($1 + 2\!\cdot\!3^7 = 5^4\!\cdot\!7$, $q = 1.568$) & $8.38$ & $+3.04$ & $+0.3622$ & $\emptyset$ & Exact $1 - 1/q$ \\
Wild $1 + 80 = 81$ ($2 \mid v_2(80) = 4$) & $4.39$ & $+1.67$ & $+0.3809$ & $\{2\}$ & $+\ln 2/\ln 81$ shift \\
Controls ($3 + 5 = 8$; $14 + 15 = 29$) & $2.08;\, 3.37$ & $-1.79;\, -6.01$ & $-0.86;\, -1.78$ & $\emptyset$ & Negative $L_{\min}$ \\
$E : y^2 = x^3 - 2$, $kP$ ($k = 1, \dots, 4$) & $1.10 \to 21.57$ & $+1.69 \to +4.33$ & $+1.54 \to +0.20$ & $\{2\}$ ($4P$) & Empirical decay \\
\bottomrule
\end{tabular}
\caption{Exact \texttt{Fraction}-LLL global adelic log-tangent lattice derivations (all verified to $0$ $p$-adic and tangent replay error). On $1 + 80 = 81$, wild ramification at $p = 2$ erases the $p = 2$ pole and raises $L_{\min}/h$ from $1 - 1/q = 0.2260$ to $0.3809$.}\label{tab:logtangent}
\end{table}

\section{Concluding Remarks}\label{sec:concluding}

Theorems~\ref{thm:nogo} and~\ref{thm:ii1-antipodal} explain why realizing a \texttt{GaussianModel K} requires infinite-dimensional non-commutative geometry distinct from standard freely independent $\mathrm{II}_1$-factor spectral filtrations: finite-rank spaces collapse into a single adapted basis via flat apartments, while freely independent symmetric operators in a $\mathrm{II}_1$ factor lock into strict antipodality ($\langle F^{(A)}, F^{(B)} \rangle = -\|F^{(A)}\|^2$) and inflate tropical Fuglede--Kadison pair log-volumes to the exact Fr\'echet--Hoeffding counter-monotone quantile integral of Theorem~\ref{thm:free-trop-fk} ($\sqrt{2/\pi}$ for Gaussian spectra, $\frac{8}{3\pi}$ for Wigner semicircular spectra).
At the same time, Theorem~\ref{thm:padic-bp} and~\eqref{eq:adelic-lattice} show that the local $p$-adic Busemann and log-tangent structures descend cleanly to exact, ultrafilter-free integer linear algebra on rational shadows $\Q^N$.

\end{document}